\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\Zs}{\mathcal Z}

\newcommand{\R}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\la}{\lambda}
\newcommand{\dist}{\operatorname{dist}}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}

\newcommand{\Prb}{\mathbb P}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\V}{\mathcal V}
\newcommand{\HS}{\mathfrak S_2}
\newcommand{\ii}{\mathrm i}
\title{Central eigenvalues of weighted Laplace kernels and a strong Szeg\H{o} formula}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
On analytic grids separated from zero with one regular free interval, we derive a relative asymptotic for individual central eigenvalues of weighted Laplace kernels. The spectral exponent and the factor $2\pi$ persist. The weight on the Laplace variable contributes a harmonic average of its logarithm. At fixed count the associated subset law differs by $O(n^{-1})$ in total variation from a diagonally weighted Cauchy law. The main tool is a strong Szeg\H{o} formula with an $O(n^{-1})$ remainder uniform over arbitrary distinct nodes in a positive compact interval. For the logarithmic test we identify twice its quadratic term with the variance parameter of Hachem, Loubaton and Najim by an exact finite-dimensional identity.
\end{abstract}

\section{Central eigenvalues}
For $0<q<1$ fixed, we study $|k-nq|\le K_0$ with $K_0$ fixed. Eigenvalues are numbered from one in decreasing order. We use the following hypotheses from \cite{Z20,Z21}, with a positive lower endpoint.

\paragraph{Grid.} The map $\ph$ is real analytic near $[0,1]$, with $0<a=\ph(0)<\ph(1)=b$ and $\ph'>0$ on $[0,1]$. These assumptions imply the grid bounds of \cite{Z20} by the mean value theorem. Set
\[
 t_i=(i+1/2)/n,\quad x_i=\ph(t_i),\quad w_i=\ph'(t_i)/n,\quad 0\le i<n .
\]
For mass $v\in(0,1)$ let $\rho_v$ minimize the energy with kernel
\[
 K(t,s)=2\log\frac{\ph(t)+\ph(s)}{|\ph(t)-\ph(s)|}
\]
among densities of mass $v$ between zero and one. Write $S_\ph(v)=\max K\rho_v$ and identify densities with measures in integrals.
For all $v$ near $q$ assume $\supp(1-\rho_v)=[l(v),u_+(v)]\Subset(0,1)$ with continuous endpoints. There $1-\rho_v$ is strictly below one and equals a smooth strictly positive factor times $\sqrt{(t-l(v))(u_+(v)-t)}$ up to both ends. This is the regular free interval condition. Examples include $\ph(t)=a+t$ and $\ph(t)=ae^{ct}$ for $a,c>0$ by \cite[Theorem 1.3]{Z20}.

\paragraph{Weights.} The function $\chi>0$ is smooth on $(0,1)$, with $\chi(t_i)^{\pm1}$ bounded by a fixed power of $n$ times a constant. The measurable function $\theta>0$ on $[0,\infty)$ satisfies $\theta(u)\le C e^{Cu}$ and $F=\log\theta$ extends smoothly to a neighborhood of $[0,2/a]$. Throughout, $n$ is sufficiently large for convergence. Define
\[
 (A_{\theta,\chi})_{ij}=\chi(t_i)\chi(t_j)\sqrt{w_iw_j}
 \int_0^\infty e^{-(x_i+x_j)r}\theta(r/n)\dd r .
\]
The square roots of the eigenvalues are the singular values of the sampled weighted Laplace transform from real $L^2(0,\infty)$ to $\R^n$ given by
\[
 g\longmapsto\left(\chi(t_i)\sqrt{w_i}
 \int_0^\infty e^{-x_i r}\theta(r/n)^{1/2}g(r)\dd r\right)_{i=0}^{n-1}.
\]
The case $\theta=1$ is the weighted Cauchy matrix. We allow arbitrary fixed amplitudes, for example $\theta(u)=1+cu^2$ with $c>0$.

\paragraph{Two measures.} Put $x_-=\ph(l(q))$, $x_+=\ph(u_+(q))$ and define the probability $\omega_q$ by
\[
 \ph_*\omega_q(\dd x)=
 \frac{c_q\dd x}{\sqrt{(x^2-x_-^2)(x_+^2-x^2)}}\quad(x_-<x<x_+).
\]
Define
\[
 p_x(y)=\frac{2x}{x^2+y^2},\qquad r_q(y)=\int_0^1 p_{\ph(t)}(y)\rho_q(t)\dd t .
\]
Let $\omega_q^*$ be the image under $y\mapsto r_q(y)$ of
\[
 \frac{c_q\dd y}{\sqrt{(y^2+x_-^2)(y^2+x_+^2)}},\quad y>0 .
\]
Its normalization follows below.
\begin{theorem}\label{main}
Under these hypotheses, uniformly in the stated window,
\[
 \la_k(A_{\theta,\chi})=2\pi\exp\left\{
 -nS_\ph((k-1/2)/n)+2\omega_q(\log\chi)+\omega_q^*(F)
 \right\}(1+o(1)).
\]
\end{theorem}
For example, $\theta(u)=1+cu$ with $c>0$ gives the kernel
\[
 \frac1{x+y}+\frac{c}{n(x+y)^2}.
\]
The effective weight is
\begin{equation}\label{eff}
 f_\theta(x)=\pi^{-1}\int_0^\infty p_x(y)F(r_q(y))\dd y,\qquad
 \chi_\theta(t)=\chi(t)e^{f_\theta(\ph(t))/2}.
\end{equation}
This Poisson integral on the positive real axis extends holomorphically in $x$ to $\Re x>0$ by locally uniform domination. Substitution $u=x^2$ and the elementary arcsine integral give
\[
 \frac1\pi\int p_x(y)\dd(\ph_*\omega_q)(x)
 =\frac{c_q}{\sqrt{(y^2+x_-^2)(y^2+x_+^2)}}.
\]
Indeed the remaining integral is the average of $(u+y^2)^{-1}$ under the arcsine law on $[x_-^2,x_+^2]$, evaluated by the cosine substitution. Integrating first in $y$ proves normalization. Thus $2\omega_q(\log\chi_\theta)=2\omega_q(\log\chi)+\omega_q^*(F)$.

\paragraph{Relation to earlier work.}
We use the Cauchy eigenvalue and fluctuation results of \cite{Z20,Z21}. B\"ottcher \cite{Bo} studies compressions of Toeplitz operators to model spaces. Here the weight acts in the variable Fourier dual to the boundary coordinate. The half-line determinant calculation is related to Wiener--Hopf trace formulas \cite{So} and to semiclassical fluctuation results for fermions \cite{DL}. The conditional Laplace variables have the generalized Wishart distribution of Borodin and P\'ech\'e \cite{BP}. Gaussian limits for Gram matrices with a variance profile are known for the log determinant \cite{HLN} and have been studied for analytic statistics in \cite{WPJ}. We focus on a uniform Laplace transform estimate and its application to individual eigenvalues. Section~\ref{wish} compares the variance parameters exactly.

\section{A uniform determinant estimate}
For a set $I$ of $m\le n$ distinct nodes in $[a,b]$, independent of any grid assumptions, put
\[
 v_I=n^{-1}\sum_{i\in I}p_{x_i},\quad
 \Phi(u)=\int_0^u F(s)\dd s,\quad
 \V(G)=\frac1{16\pi^2}\iint_{\R^2}
 \frac{|G(y)-G(t)|^2}{(y-t)^2}\dd y\dd t.
\]
\begin{theorem}\label{sz}
For the weight above,
\[
 \log\frac{\det[\int_0^\infty e^{-(x_i+x_j)r}\theta(r/n)\dd r]_{i,j\in I}}
 {\det[(x_i+x_j)^{-1}]_{i,j\in I}}
 =\frac n\pi\int_0^\infty\Phi(v_I(y))\dd y+\V(F\circ v_I)+O(n^{-1}).
\]
The constant depends only on $a,b$ and the weight. No spacing, limiting measure or lower bound on $m/n$ is required.
\end{theorem}

\begin{remark}
With $u=e^{-r/n}$ the two matrices are Gram matrices of the powers
$u^{nx_i}$ on $(0,1)$, a M\"untz system, for the measures
$n\theta(-\log u)\dd u/u$ and $n\dd u/u$, respectively.
For consecutive nodes $x_i=a+i/n$ starting at $i=0$ they are
Hankel matrices with varying weights, a setting related to the
one-cut matrix model methods of \cite{BG1}. Strong asymptotics
of M\"untz orthogonal polynomials are studied in \cite{St}.
The present estimate allows arbitrary distinct nodes in $[a,b]$.
\end{remark}

\subsection{Localization in the Laplace variable}
Let $\Pi$ project onto the span of $e^{-x_i r}$ in $L^2(0,\infty)$. Changing from this basis to an orthonormal one identifies the determinant ratio with the determinant of the compressed multiplication form. Choose $R>2/a$ within the smooth region. For any ordering of the nodes, the rational functions
\[
 b_j(z)=\frac{\sqrt{2x_j}}{z+x_j}
 \prod_{\ell<j}\frac{z-x_\ell}{z+x_\ell}
\]
are Laplace transforms of an orthonormal basis. Indeed partial fractions give membership, the zeros give orthogonality to earlier exponentials and Plancherel on the imaginary axis gives unit norm. For $0<\delta<a$, Plancherel on $\Re z=-\delta$ bounds the squared norm of the inverse transform multiplied by $e^{\delta r}$ by
\[
 \frac a{a-\delta}\left(\frac{a+\delta}{a-\delta}\right)^{2n}.
\]
Choose $\delta$ so $\delta R>\log((a+\delta)/(a-\delta))$, possible by the derivative at zero. Replace $F$ by a real $C_c^\infty(\R)$ extension agreeing through $R$. The trace norm of the difference of compressed forms is bounded by the trace with the absolute weight difference. Summing the preceding bounds times $C'e^{-(2\delta-C/n)nR}$ gives $O(e^{-cn})$ for some $c>0$. The new compression is bounded below by $e^{-\|F\|_\infty}$, so interpolation gives the same error in the log determinant. Neither main term changes.

\subsection{The finite projection and the trace}
Use the unitary transform with kernel $e^{iry}/\sqrt{2\pi}$ and put $D=-\ii\partial_y$, $h=1/n$. Write $P_\pm$ for the positive and negative spectral projections of $D$. With
\[
 U(y)=\prod_{i\in I}\frac{y-\ii x_i}{y+\ii x_i}
\]
the transformed projection is $\Pi=P_+-UP_+U^*$. Indeed each factor preserves the positive Hardy space and has range the functions vanishing at $\ii x_i$ there (division removes the zero and preserves the boundary norm). Iteration gives the claim by the reproducing kernels. Equivalently, summing the preceding basis kernels telescopes to
\[
 \Pi(y,t)=\frac{\ii}{2\pi}\frac{1-U(y)\overline{U(t)}}{y-t}.
\]
The diagonal is interpreted by continuity. All derivatives of $v=v_I$ have uniformly bounded $L^1$ and supremum norms. Since $U'/U=\ii nv$, integration of the shifted finite-rank kernel gives
\[
 \tr(\Pi e^{\ii shD})=\frac{1}{2\pi\ii hs}\int_{\R}
 \left[\exp\left(\ii n\int_{y-hs/2}^{y+hs/2}v(t)\dd t\right)-1\right]\dd y.
\]
The $L^1$ error in replacing the phase by $sv(y)$ is at most $h^2|s|^3\|v''\|_1/24$ by symmetric Taylor expansion. Integrate against the Fourier coefficient density of $F$, with $F(u)=\int\widehat F(s)e^{\ii su}\dd s$. Using $(e^{\ii sv}-1)/(\ii s)=\int_0^v e^{\ii st}\dd t$ and evenness gives
\begin{equation}\label{mean}
 \tr(\Pi F(hD))=\frac n\pi\int_0^\infty\Phi(v(y))\dd y+O(h).
\end{equation}
\section{The centered determinant}
Set $P=P_-$, $Q=P_+$ and $A_h=U^*F(hD)U=F(hD+v)$. Then $U^*\Pi U=P-R_0$ where $R_0=U^*PU\le P$ commutes with $A_h$. For bounded self-adjoint $A$ with $PAQ\in\HS$ define, on the range of $P$,
\[
 W_A(s)=Pe^{sA}P,\qquad
 \mathcal R(A)=\log\det(W_A(1)e^{-PAP}).
\]
By Duhamel's formula $Qe^{sA}P\in\HS$ as well, so the determinant is well defined, as shown in the proof of Lemma~\ref{stab}.
We use the continuous logarithm from $s=0$. On $R_0$ the product for $A_h$ is the identity. On the orthogonal difference it is finite dimensional. Thus the log ratio in Theorem~\ref{sz} equals \eqref{mean} plus $\mathcal R(A_h)$, exactly before taking the trace asymptotic.

\begin{lemma}\label{blocks}
Let $A_0$ be multiplication by $F(v)$. For $B_h=A_h$ or $e^{sA_h}$, $0\le s\le1$, and corresponding $B_0$, we have
\begin{align*}
 \|B_h-B_0\|_{H^1\to L^2}&=O(h),&
 \|[D,B_h]\|_{L^2\to L^2}&=O(1),\\
 \|P(B_h-B_0)Q\|_{\HS}&=O(h),&
 \|PB_hQ\|_{\HS(L^2,H^1)}&=O(1).
\end{align*}
Here $\HS$ denotes the Hilbert--Schmidt class. The estimates also hold with the projections exchanged and the bounds without differences include $h=0$.
\end{lemma}
\begin{proof}
Subtract the constant one in the exponential case. Both scalar functions now have uniformly rapidly decreasing Fourier transforms. For each Fourier mode,
\[
 e^{\ii t(hD+v)}u(y)=a_{h,t}(y)u(y+ht),\qquad
 a_{h,t}(y)=\exp\left(\ii\int_0^t v(y+hs)\dd s\right).
\]
This follows from conjugating translations by $U$, and holds at zero by substitution. Translation differs from the identity by at most $h|t|$ from $H^1$ to $L^2$. The amplitude difference is at most $ht^2\|v'\|_\infty/2$ and $\|\partial_y a_{h,t}\|_\infty\le |t|\|v'\|_\infty$. These prove the first line.

For the second, $\|a_{h,t}-1\|_{H^2}\le C(1+|t|)^4$ and
$\|a_{h,t}-a_{0,t}\|_{H^2}\le Ch(1+|t|)^6$. Indeed for each derivative of order $j\le2$ the phase difference has $L^2$ and supremum norms bounded by $ht^2/2$ times the corresponding norms of $v^{(j+1)}$. Apply the chain rule twice and use $|e^{\ii u}-e^{\ii w}|\le |u-w|$.
In frequency coordinates the off-diagonal kernel of multiplication by $d$ followed by translation is
$\widehat d(\xi-\eta)e^{\ii ht\eta}$ on $\xi<0<\eta$. The constant part drops out. For fixed $\xi-\eta$ the section has length $|\xi-\eta|$ and both frequencies have absolute value at most that length. Thus the squared Hilbert--Schmidt norm into $H^1$ is bounded by
\[
 \int_{\R}(|u|+|u|^3)|\widehat d(u)|^2\dd u .
\]
For the difference first change amplitudes, then use $|e^{\ii ht\eta}-1|\le h|t||\xi-\eta|$ into $L^2$. Integration against the rapidly decreasing coefficients proves the claims.
\end{proof}

\begin{lemma}\label{stab}
$\mathcal R(A_h)=\mathcal R(A_0)+O(h)$ uniformly in the nodes.
\end{lemma}
\begin{proof}
For $A=A_h$ or $A_0$, put $B=PAP$. The derivative of $e^{-sB}W_A(s)$ equals
$e^{-sB}PAQe^{sA}P$, trace class by Lemma~\ref{blocks}. The factors are continuous in Hilbert--Schmidt norm by the same Fourier estimates. Integrating proves existence of the relative determinant. The two orders of multiplication are similar. Logarithmic differentiation therefore gives
\[
 \mathcal R(A)=\int_0^1\tr\big[W_A(s)^{-1}PAQe^{sA}P\big]\dd s.
\]
The inverses have norm at most $e^{\|F\|_\infty}$. They preserve $H^1$ uniformly since $[D,W_A^{-1}]=-W_A^{-1}[D,W_A]W_A^{-1}$. To justify the domain assertion, conjugate by translations and apply the inverse difference identity. The conjugated operators are norm Lipschitz by the bounded commutator, so their inverses are too. Bounded translation difference quotients characterize $H^1$ by Plancherel and Fatou's lemma.
The inverse difference identity and Lemma~\ref{blocks} now give
\[
 \|W_{A_h}^{-1}-W_{A_0}^{-1}\|_{H^1\to L^2}\le Ch.
\]
Subtract the traces one factor at a time. Pair this last difference with $PA_hQ$ into $H^1$. For either remaining difference use the Hilbert--Schmidt difference bound. In each case the product of two Hilbert--Schmidt norms controls the trace norm and gives $O(h)$.
\end{proof}

\subsection{Evaluation at one boundary}\label{boundary}
For bounded $A,B$ with trace class commutator,
\[
 \det(e^Ae^Be^{-A-B})=\exp(\tr[A,B]/2),\qquad
 \det(e^Ae^Be^{-A}e^{-B})=\exp(\tr[A,B]).
\]
For the first identity differentiate the product with $A,B$ scaled by $s$. Its right logarithmic derivative is
$e^{sA}(A-e^{sB}Ae^{-sB})e^{-sA}$, trace class with trace $s\tr[A,B]$ by integration of the commutator. This proves both determinant existence and the formula. For the second multiply by the inverse of the reversed-order first product.

Let $G=F(v)-F(0)$, and write $G=G_++G_-$ by frequency sign. These parts have integrable Fourier transforms since $G\in H^2$. For either half-line projection $P$ write $T(d)=PdP$ for compressed multiplication. Let $G_{\rm in}$ have frequencies of the same sign as $P$ and $G_{\rm out}$ the other sign. Set $A=T(G_{\rm out})$, $B=T(G_{\rm in})$. Invariance of the appropriate half-lines under one-sided multiplication gives
\[
 T(e^G)=e^Ae^B,\qquad [A,B]=PG(1-P)GP .
\]
Indeed $T(d_{\rm out}d_{\rm in})=T(d_{\rm out})T(d_{\rm in})$, whereas the reverse order loses the cross term. The commutator is trace class and
\[
 \tr[A,B]=\tfrac12\|[P,G]\|_{\HS}^2=2\V(G)
\]
by the off-diagonal Hardy kernel $\pm\ii/(2\pi(y-t))$. Constants cancel from the centered product. The first determinant identity yields $\mathcal R(A_0)=\V(G)$. This proves Theorem~\ref{sz} together with Lemma~\ref{stab} and \eqref{mean}.

\begin{remark}
Separation from zero matters for uniformity over subsets. For a single node $1/(2n)$ and $\theta(u)=e^{-cu}$, $c>0$, the exact logarithm is $-\log(1+c)$. The two terms predict $-c+c^2/2$: here $v(y)=(n^2y^2+1/4)^{-1}$, and $\widehat v(t)=n^{-1}e^{-|t|/(2n)}$ gives the quadratic term by the half-line kernel calculation. This example concerns the uniform determinant estimate only.
\end{remark}

\section{Exponential control at fixed count}
For a positive definite matrix $A$ let $\Zs_{n,k}(A)$ be the sum of its principal minors of order $k$, and $\Prb_k^A$ their normalized law. For $A=A_{1,\chi}$ we write $\EE_k^\chi$ for expectation. Put
\[
 \Sigma_I(f)=\sum_{i\in I}f(t_i),\quad X_n(f)=\Sigma_I(f)-n\rho_q(f),
 \quad \Delta_I=n(v_I-r_q),\quad
 Q_I=\frac1n\int_0^\infty\Delta_I(y)^2\dd y .
\]

\begin{lemma}\label{exp}
For every fixed $C>0$ we have, uniformly in the count window,
\[
 \EE_k^\chi e^{CQ_I}=1+O(n^{-1}),\qquad
 \EE_k^\chi\|\Delta_I\|_{H^1(\R)}^2=O(1).
\]
\end{lemma}
\begin{proof}
Use the unconditioned law proportional to $z^{|I|}\det A[I]$, where $A=A_{1,\chi}$ and $z=e^{nS_\ph(q)}$. We spell out the inputs from \cite[Theorem 1.1 and Sections 3--5]{Z21}. The count has bounded variance and uniformly positive probability at each integer in our window. These follow from the moving discrete Gaussian law with geometric tail domination in that proof. For each fixed real analytic $f$, $X_n(f)$ is tight by the conditional fluctuation result, since its centering correction is affine in $|I|-nq$ with fixed coefficients and the counts are tight after this shift.

For a bounded $C^1$ family and $|s|\le A_*$ fixed, tilt by $e^{s\Sigma_I(f)}$, replacing $\chi$ by $\chi e^{sf/2}$. Each eigenvalue of $zA$ changes by a factor between $e^{\pm |s|\|f\|_\infty}$ by the min--max principle applied to $A^{1/2}\operatorname{diag}(e^{sf})A^{1/2}$. The count variance is the sum of $u/(1+u)^2$ over eigenvalues $u$ of $zA$, by the generating determinant. Thus the tilted variance $V_s$ stays bounded, as each summand changes by at most a factor $e^{|s|\|f\|_\infty}$.
The finite commutator estimate of \cite[Section 5]{Z21} gives
\[
 \Var_s\Sigma_I(f)\le L_f^2(4b^4 V_s^2+V_s),\qquad
 L_f=\max\{\|f\|_\infty,\|f'\|_\infty/\min(\ph^2)'\}.
\]
Here the denominator is positive. Integrating this bound twice as the second derivative of the log moment generating function bounds
$\EE\exp(s(\Sigma_I(f)-\EE\Sigma_I(f)))$ uniformly.

Take a bounded complex neighborhood of $[0,1]$ with closure inside the domain of $\ph$ and $\Re\ph>a/2$. On the real Banach space of continuous functions on its closure holomorphic inside and real on the interval, the linear forms $\EE X_n(f)$ are pointwise bounded by tightness and the variance bound (use Chebyshev). Uniform boundedness gives a common operator norm. By Cauchy's estimate a bounded family in this space is bounded in $C^1$ on the interval. Combining the estimates and dividing by the window probability gives
\[
 \sup_{n,k,f}\EE_k^\chi e^{A_*|X_n(f)|}<\infty
\]
for any such family and any fixed $A_*>0$, with sufficiently large $n$.

Let $p(y)=2/(\pi(1+y^2))$ on $y\ge0$. Both $f_y(t)=p_{\ph(t)}(y)/p(y)$ and $g_y(t)=(\partial_y p_{\ph(t)}(y))/p(y)$ belong to bounded families there, by separation on compact $y$ ranges and decay at infinity. Since $\Delta_I=pX_n(f_y)$ and $\Delta_I'=pX_n(g_y)$, the second moment claim follows by integration and evenness. As $p\le1$ is a probability density, Jensen gives
\[
 e^{CQ_I}\le\int_0^\infty p(y)e^{CX_n(f_y)^2/n}\dd y .
\]
For $X=X_n(f_y)$ use $|X|\le Bn$ and
$e^{CX^2/n}-1\le (C/n)X^2e^{CB|X|}$. The exponential bound proves the first assertion.
\end{proof}
\section{Equivalence and the eigenvalue law}
\begin{theorem}\label{compare}
Put $A=A_{\theta,\chi}$, $A'=A_{1,\chi_\theta}$ and
\[
 c_n=\frac n\pi\int_0^\infty[\Phi(r_q(y))-r_q(y)F(r_q(y))]\dd y+\V(F\circ r_q).
\]
Uniformly for $|k-nq|\le K_0$,
\[
 \frac{\Zs_{n,k}(A)}{\Zs_{n,k}(A')}=e^{c_n}(1+O(n^{-1})),\qquad
 d_{\rm TV}(\Prb_k^A,\Prb_k^{A'})=O(n^{-1}).
\]
\end{theorem}
\begin{proof}
Theorem~\ref{sz} applies after cancelling the diagonal factors. Taylor expansion at $r_q$ gives
\[
 \log\frac{\det A[I]}{\det A'[I]}=c_n+e'_I+e''_I,\quad
 |e'_I|\le C(Q_I+n^{-1}),\quad e''_I=\V(F\circ v_I)-\V(F\circ r_q).
\]
Indeed the linear term contributes $\sum_{i\in I}f_\theta(x_i)$ minus the integral of $nr_qF(r_q)/\pi$, and the sum is absorbed by \eqref{eff}. Both profiles lie in $[0,2/a]$. After subtracting $F(0)$ their compositions with $F$ have uniformly bounded $H^1$ norm. By the chain rule their difference has $H^1$ norm at most $C\|\Delta_I\|_{H^1}/n$, using $\|r_q'\|_\infty<\infty$. The difference quotient form is continuous on $H^1$ by splitting at $|y-t|=1$ and using the translation bound in the near part. Hence $|e''_I|\le C$ and $\EE_k^{\chi_\theta}|e''_I|=O(n^{-1})$ by Lemma~\ref{exp}. That lemma applies since the added log weight is analytic and bounded. Now
\[
 |e^{e'_I+e''_I}-1|\le e^{|e''_I|}(e^{|e'_I|}-1)+e^{|e''_I|}|e''_I|.
\]
Taking expectations under $A'$ gives $O(n^{-1})$. Summation proves the ratio, and dividing the exponential by its expectation gives the likelihood ratio, proving the total variation bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Write $a_k(A)=\Zs_{n,k}(A)/\Zs_{n,k-1}(A)$. The common factor $e^{c_n}$ cancels by Theorem~\ref{compare} applied in a window enlarged by one. By \cite[Section 3]{Z21} for the weighted Cauchy law,
\[
 a_k(A')=2\pi\exp\{-nS_\ph((k-1/2)/n)+2\omega_q(\log\chi_\theta)\}(1+o(1)).
\]
This also follows from the count probability ratio there, using differentiability at $q$. In every fixed enlarged window we therefore have
$a_{k+j}(A)/a_k(A)\to e^{-jS_\ph'(q)}$ for fixed integer $j$, with $S_\ph'(q)>0$. The distinct exponentials are independent and the weight is positive, so $A$ is positive definite. The minor sums are the coefficients of $\det(1+zA)$. Proposition 9.1(ii) of \cite{Z20} yields $\la_k(A)/a_k(A)\to1$ along every sequence in the window. Equation~\eqref{eff} and the measure identity finish the proof.
\end{proof}

\begin{corollary}\label{cons}
Let $\varrho=e^{-S_\ph'(q)}$. Under the hypotheses of Theorem~\ref{main} the following hold, with the first two limits uniform in the stated window.
\begin{enumerate}
\item $\la_{k+1}(A_{\theta,\chi})/\la_k(A_{\theta,\chi})\to\varrho$, independently of $\theta$ and $\chi$.
\item
\[
 \frac{\la_k(A_{\theta,\chi})}{\la_k(A_{1,\chi})}
 \longrightarrow \exp\{\omega_q^*(\log\theta)\}.
\]
This limit is multiplicative in $\theta$ and depends only on its values on $(0,r_q(0)]$.
\item For bounded real $s$ (possibly depending on $n$) put
\[
 \Xi_n=nq+\frac12+
 \frac{\log(2\pi)+2\omega_q(\log\chi)+\omega_q^*(\log\theta)-s}{S_\ph'(q)} .
\]
If $\dist(\Xi_n,\mathbb Z)$ stays bounded below by a positive constant, then exactly $\lfloor\Xi_n\rfloor$ eigenvalues of $A_{\theta,\chi}$ exceed $\exp\{-nS_\ph(q)+s\}$ for all sufficiently large $n$.
\end{enumerate}
\end{corollary}
\begin{proof}
Subtract the logarithmic asymptotics in Theorem~\ref{main}, enlarging the window by one for the first assertion. Differentiability at $q$ gives the first limit. The second uses that $\omega_q^*$ is carried by $(0,r_q(0)]$, and multiplicativity follows by linearity of integration. For the third assertion the same expansion gives
\[
 \log\la_k(A_{\theta,\chi})+nS_\ph(q)-s
 =S_\ph'(q)(\Xi_n-k)+o(1).
\]
Since $\Xi_n-nq$ is bounded, a fixed window contains both $\lfloor\Xi_n\rfloor$ and its successor. At these two indices the signs are respectively positive and negative for large $n$, by the separation assumption and $S_\ph'(q)>0$. Monotonicity gives the count.
\end{proof}

\begin{corollary}[One-sided bounds for power kernels]\label{power}
Retain the grid, free interval and $\chi$ hypotheses of Theorem~\ref{main}. For $\beta>-1$, $\beta\ne0$, take $\theta(u)=u^\beta$ for $u>0$, so the kernel is $\Gamma(1+\beta)n^{-\beta}(x+y)^{-1-\beta}$. Write $\la^\circ_{n,k}$ for the leading expression in Theorem~\ref{main} with $\log\theta(u)=\beta\log u$. Uniformly in the stated window,
\[
 \limsup_{n\to\infty}\frac{\la_k(A_{\theta,\chi})}{\la^\circ_{n,k}}\le1
 \quad(\beta>0),\qquad
 \liminf_{n\to\infty}\frac{\la_k(A_{\theta,\chi})}{\la^\circ_{n,k}}\ge1
 \quad(-1<\beta<0).
\]
Here the bounds hold along every sequence of admissible indices.
\end{corollary}
\begin{proof}
The Laplace integral converges at zero since $\beta>-1$. For $\eps>0$ the weight $\theta_\eps(u)=(u+\eps)^\beta$ satisfies Theorem~\ref{main}. For $\beta>0$ we have $\theta\le\theta_\eps$ almost everywhere, hence $A_{\theta,\chi}\le A_{\theta_\eps,\chi}$ as quadratic forms by integrating a squared modulus. The eigenvalues are ordered by the min--max principle. For $\beta<0$ both inequalities reverse. Since $r_q(y)$ is comparable to $y^{-2}$ at infinity and the defining density in $y$ is $O(y^{-2})$, we have $\omega_q^*(|\log u|)<\infty$. For $0<\eps\le1$ the functions $\log(1+r_q(0))-\log(u+\eps)$ are nonnegative on the support up to null sets and increase as $\eps\downarrow0$. Thus the regularized leading term divided by $\la^\circ_{n,k}$ tends to one by monotone convergence, independently of $n,k$. Take the upper or lower limit in $n$ first and then let $\eps\downarrow0$.
\end{proof}

\begin{corollary}
At activity $z=e^{nS_\ph(q)+s}$, uniformly for bounded $s$, the full subset laws for $A$ and $A'$ have total variation distance $o(1)$. In particular the count and joint weak limits of \cite[Theorem 1.1]{Z21} transfer with $\chi$ replaced by $\chi_\theta$.
\end{corollary}
\begin{proof}
The adjacent probability ratios $za_k$ decrease by Newton's inequalities. In a sufficiently large fixed count window the outward ratios at both ends are less than $1/2$ for large $n$ by the preceding proof. Both tails beyond the window are bounded by geometric series times the endpoint probabilities. These probabilities can be made arbitrarily small by first using the same ratio bound outside a smaller fixed window. On the enlarged fixed window the laws conditioned to stay there differ by $O(n^{-1})$ in total variation, by Theorem~\ref{compare} and normalization. Let the window grow after passing to the limit.
\end{proof}

\section{A finite identity for the Wishart variance parameter}\label{wish}
For $m$ nodes let $Y$ have independent centered circular complex Gaussian entries with $\EE|Y_{ij}|^2=(x_i+x_j)^{-1}$. By \cite[Proposition 1]{BP}, the squared singular values have density proportional to $\det[e^{-x_i r_j}]^2$ on the ordered chamber. Expanding both determinants and integrating shows that the ratio in Theorem~\ref{sz} equals
$\EE\exp(\tr F(YY^*/n))$. In this identity $F$ denotes the original log weight. The expansion for a scalar multiple of a smooth compactly supported test is uniform over bounded real multiples by the proof. Its quadratic coefficient is $\V(F\circ v_I)$.

We now take $m=n$ and write $v=v_I$, $C_{ij}=(x_i+x_j)^{-1}$. Fix $\rho>0$. For the logarithmic test $\log(\rho+u)$, the complex Gaussian variance parameter of \cite[Theorems 2.3, 3.1 and 3.2]{HLN} is
\begin{equation}\label{hl}
 -\log\det(1-J),\qquad
 J_{ij}=\frac{\sum_l C_{li}C_{lj}d_l^2}{n^2(1+\delta_i)^2},
 \qquad \delta_i=n^{-1}\sum_j C_{ij}d_j,
\end{equation}
where $d_i=1/(\rho(1+\delta_i))$. Indeed the fourth cumulant vanishes. The square symmetric profile gives identical row and column equations: if the column solution is $\widetilde d_i=1/(\rho(1+\delta_i))$, equation (2.1) of \cite{HLN} gives $d_i=1/(\rho(1+(C\widetilde d)_i/n))$. The coupled positive solution is unique. In logarithmic coordinates the map on either side has absolute row sums $\delta_i/(1+\delta_i)<1$ uniformly on the box $0<d_i,\widetilde d_i\le1/\rho$. It maps this box into itself and is a contraction in the complete log-coordinate metric. Symmetry gives $d=\widetilde d$.

\begin{proposition}\label{identity}
For every such finite set,
\[
 -\log\det(1-J)=2\V(\log(1+v/\rho)).
\]
The identity compares two deterministic expressions. Neither side is asserted to equal the exact finite-sample variance.
\end{proposition}
\begin{proof}
Put $D_d=\operatorname{diag}(d_i)$, $B=(\rho/n)D_d C D_d$.
Equation~\eqref{hl} gives $J=D_d B^2D_d^{-1}$. The row sums of $B$ are $\delta_i/(1+\delta_i)<1$.
Define the rational function
\[
 \mathcal M(z)=1+\frac1n\sum_j\frac{d_j}{x_j+z}.
\]
Since $\mathcal M(x_i)=1/(\rho d_i)$, comparison of simple principal parts at $\pm x_i$ and of limits at infinity proves
\[
 \mathcal M(z)\mathcal M(-z)=1+\frac1{n\rho}\sum_j\frac{2x_j}{x_j^2-z^2}.
\]
This gives an explicit solution. In increasing node order let $\alpha_i$ be the unique zero of the right side in $(x_i,x_{i+1})$, with $x_{n+1}=\infty$. Existence and uniqueness follow from strict increase between poles and the limit one at infinity. Since $\Re \mathcal M>0$ on the closed right half-plane,
\[
 \mathcal M(z)=\prod_j\frac{z+\alpha_j}{z+x_j},
 \qquad d_i=\frac{1}{\rho \mathcal M(x_i)}.
\]

Write $G(y)=\log(1+v(y)/\rho)$ and $g_\pm(y)=\log \mathcal M(\mp\ii y)$ with branches vanishing at infinity. Then $G=g_++g_-$ and $g_\pm$ have the indicated frequency signs, by integrating $(u\mp\ii y)^{-1}$ from $x_j$ to $\alpha_j$ and summing. Work with $P=P_+$ and $T$ as in Section~\ref{boundary}. Put $A_-=T(g_-)$, $A_+=T(g_+)$ and
\[
 b_0(y)=\mathcal M(-\ii y)/\mathcal M(\ii y).
\]
The symbol is unimodular. One-sided factorization and the second commutator identity of Section~\ref{boundary} give
\[
 \det(T(b_0)T(\overline b_0))
 =\det(e^{-A_-}e^{A_+}e^{A_-}e^{-A_+})
 =\exp(-\tr[A_-,A_+])=\exp(-2\V(G)).
\]
On the other hand the product is $1-HH^*$, $H=P b_0(1-P)$. Only the positive frequencies of $b_0$ contribute. As a function of $z=\ii y$, $\mathcal M(-z)/\mathcal M(z)$ has right half-plane poles precisely at $x_j$, with principal parts
\[
 \frac{d_j}{n \mathcal M(x_j)(x_j-z)}
 =\frac{\rho d_j^2}{n(x_j-z)} .
\]
All remaining partial fractions have negative frequencies, apart from the constant. Since $(x_j-\ii y)^{-1}=\int_0^\infty e^{-x_j u}e^{\ii yu}\dd u$, reflection of the negative frequencies identifies $H$ with the positive finite rank kernel
\[
 \sum_j\frac{\rho d_j^2}{n}e^{-x_j(u+w)},\qquad u,w>0 .
\]
The Gram matrix of its factors is exactly $B$. Consequently $\det(1-HH^*)=\det(1-B^2)=\det(1-J)$, as claimed.
\end{proof}

\paragraph{Scope.} The logarithmic comparison is independent of the central eigenvalue proof. The smooth positive weight assumption excludes a zero or pole at the origin. Fixed unscaled Laplace densities that would lead to an $n$-dependent singular log weight need separate estimates.

\section{Numerical checks}
We first test Theorem~\ref{main} directly with $\ph(t)=1+t$, $\chi=1$ and $k=nq$. Write $R_n$ for $\la_k(A_{\theta,1})$ divided by the leading expression in that theorem. The last column uses unrounded values and is a numerical extrapolation only. The script \texttt{central22.py} evaluates the equilibrium quantities by quadrature and diagonalizes the matrices at two working precisions.
\begin{center}
\begin{tabular}{ccrrrr}
\toprule
$q$ & $\theta(u)$ & $R_{12}$ & $R_{24}$ & $R_{48}$ & $2R_{48}-R_{24}$\\
\midrule
$1/4$ & $1+3u$ & 0.86682 & 0.93571 & 0.96842 & 1.00113\\
$1/4$ & $1+5u^2$ & 0.86669 & 0.93504 & 0.96794 & 1.00085\\
$1/2$ & $1+3u$ & 0.93206 & 0.96675 & 0.98356 & 1.00036\\
$1/2$ & $1+5u^2$ & 0.92406 & 0.96266 & 0.98149 & 1.00032\\
$3/4$ & $1+3u$ & 0.95996 & 0.98080 & 0.99062 & 1.00044\\
$3/4$ & $1+5u^2$ & 0.95531 & 0.97845 & 0.98944 & 1.00043\\
\bottomrule
\end{tabular}
\end{center}

The accompanying script \texttt{check22.py} uses an independent random sample for each row (NumPy default generator, seed 22028, uniform on $[0.3,1.3]$). It evaluates \eqref{hl} by fixed-point iteration and separately computes $2\V(G)$ from 8192 equally spaced angles. Indeed the change $y=\tan(\psi/2)$ converts the quotient measure $\dd y\dd t/(y-t)^2$ to $\dd\psi\dd\gamma/(4\sin^2((\psi-\gamma)/2))$. Integrating Fourier modes gives $2\V(G)=\sum_{j\ge1}j|u_j|^2$ with $u_j$ the complex Fourier coefficients of $G(\tan(\psi/2))$. The table uses unrounded values for the difference.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$&$\rho$&$-\log\det(1-J)$&$2\V(G)$&Absolute difference\\
\midrule
10&0.5&0.232225100765&0.232225100765&$9.71\cdot10^{-16}$\\
40&0.5&0.221669077374&0.221669077374&$5.27\cdot10^{-16}$\\
160&0.5&0.206240095389&0.206240095389&$1.64\cdot10^{-15}$\\
40&0.05&0.841878425136&0.841878425136&$3.33\cdot10^{-16}$\\
40&3&0.029342359913&0.029342359913&$2.12\cdot10^{-16}$\\
\bottomrule
\end{tabular}
\end{center}
A final check uses $x_i=1+(i+1/2)/n$, all nodes, and $\theta(u)=1+3u$. With $s=x_i+x_j$ the two Hankel matrices have entries $1/s+3/(ns^2)$ and $1/s$. We compute their determinants with $4n+50$ decimal digits of working precision, and integrate the leading term by adaptive quadrature. The residual is the exact-form log ratio evaluated numerically minus both terms of Theorem~\ref{sz}.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$&Log ratio&Residual&$n$ times residual\\
\midrule
12&7.11822793051&0.001821657&0.021860\\
24&14.15410726919&0.000896420&0.021514\\
48&28.22686027982&0.000444703&0.021346\\
\bottomrule
\end{tabular}
\end{center}
These computations check the normalization and illustrate the order of the remainder.

\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used extensively in developing and checking the mathematical arguments, drafting the manuscript and preparing the numerical code.


\begin{thebibliography}{99}
\bibitem{BG1} G. Borot and A. Guionnet, Asymptotic expansion of $\beta$ matrix models in the one-cut regime, \arx{1107.1167}.
\bibitem{BP} A. Borodin and S. P\'ech\'e, Airy kernel with two sets of parameters in directed percolation and random matrix theory, \arx{0712.1086}.
\bibitem{Bo} A. B\"ottcher, Borodin--Okounkov and Szeg\H{o} for Toeplitz operators on model spaces, \arx{1307.0329}.
\bibitem{DL} A. Deleporte and G. Lambert, Central limit theorem for smooth statistics of one-dimensional free fermions, \arx{2304.12275}.
\bibitem{HLN} W. Hachem, P. Loubaton and J. Najim, A CLT for information-theoretic statistics of Gram random matrices with a given variance profile, \arx{0706.0166}.
\bibitem{So} A. V. Sobolev, On the Szeg\H{o} formulas for truncated Wiener--Hopf operators, \arx{1801.02520}.
\bibitem{St} \'U. F. Stef\'ansson, \emph{Asymptotic Properties of M\"untz Orthogonal Polynomials}, Ph.D. thesis, Georgia Institute of Technology, 2010.
\bibitem{WPJ} R. Wang, G. Pan and D. Jiang, Phase transition of spectral fluctuations in large Gram matrices with a variance profile: a unified framework for sparse CLTs, \arx{2602.04302}.
\bibitem{Z20} S. Zhanakhmetov, The central eigenvalues of weighted Cauchy matrices with one free interval, \href{https://hexagonmath.org/2612.09815}{Hexagon 2612.09815} (2026).
\bibitem{Z21} S. Zhanakhmetov, Point counts and linear statistics for determinantal subsets of Cauchy matrices, \href{https://hexagonmath.org/2612.09856}{Hexagon 2612.09856} (2026).
\end{thebibliography}
\end{document}